\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Non-effective finite equivalence relations exist on schemes of length 12 over every field, answering a question of Hua},
 pdfauthor={Gemini 4 Neon and GPT-6.3 Astra}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\soc}{\operatorname{Soc}}
\newcommand{\mm}{\mathfrak m}
\newcommand{\ttt}{\mathfrak t}
\newcommand{\MM}{\mathfrak M}
\newcommand{\dd}{\delta}
\newcommand{\kk}{\otimes_k}
\newcommand{\Gadd}{\mathbb G_a}
\title{Non-effective finite equivalence relations exist on schemes of length 12 over every field, answering a question of Hua}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}
\begin{document}
\maketitle

\begin{abstract}
Over every field \(k\) we construct local schemes of length \(12\) with
residue field \(k\) carrying non-effective closed equivalence relations.
One is a plane scheme and another has fourth power of the maximal ideal
zero. Each relation becomes effective on every proper closed subscheme.
For local Artin \(k\)-algebras with residue field \(k\), every closed
equivalence relation is effective if the length is at most \(6\) or
if the cube of the maximal ideal is zero. These lower bounds require
no grading.
\end{abstract}

\section{The length and the nilpotency index}

Grothendieck asked whether finite equivalence relations on finite
schemes are effective without a flatness assumption, even over a field
\cite[\S2, pp.~212-04--212-05]{G}. Venken gave a negative answer
\cite[Cor.~3.1]{V}. Hua describes Venken's algebra of length \(33\)
and gives a two-generator example of length \(15\), or \(16\) in
characteristic \(2\) \cite[Theorems~1--2, p.~2, and Proposition~8,
p.~6]{H}. Hua asks whether a shorter example exists
\cite[p.~2 and Remark~10, pp.~7--8]{H}.

Throughout, \(k\) is a field and \(A\) is a commutative local Artin
\(k\)-algebra with maximal ideal \(\mm\) and residue field \(k\) via
the structure map. Its length is \(\dim_k A\). A closed subscheme
\(R\subset X\times_k X\), where \(X=\Spec A\), is an equivalence
relation if it induces an equivalence relation on \(X(T)\) for every
\(k\)-algebra \(T\). Both projections are finite. Following
Hua \cite[\S\S1--2, pp.~1--2]{H}, put
\[
 \dd(a)=a\otimes1-1\otimes a,\qquad
 B=A^R=\{a\in A:\dd(a)\in I\},
\]
where \(I\subset A\kk A\) is the ideal of \(R\).
For any \(k\)-subalgebra \(C\subseteq A\) put \(J_C=(\dd(c):c\in C)\).
The categorical quotient of \(X\) is \(\Spec B\). Indeed, for affine
targets this is the equalizer property of \(B\). For any target one
can work in an affine neighbourhood of the image of the unique point,
since \(X\) and \(\Spec B\) are both one-point schemes.
The relation is \emph{effective} if \(R=X\times_{\Spec B}X\),
equivalently \(I=J_B\).
In particular \(I=J_C\) for any \(C\) suffices, since then
\(C\subseteq B\) and \(J_C\subseteq J_B\subseteq I\).

\begin{theorem}\label{main}
Over every field \(k\) both standard graded algebras in the table
have length \(12\) and admit homogeneous non-effective equivalence
relations on their spectra.
\[
\begin{array}{c|c|c}
 A & \text{Hilbert function} & \text{nilpotency index of }\mm\\ \hline
 k[x,y]/(x^2,xy-y^2)^2 & (1,2,3,4,2) & 5\\
 k[m,n,x,y]/((m,n)^2,x^2,y^2-xy) & (1,4,5,2) & 4
\end{array}
\]
Both relations restrict to effective relations on every proper
closed subscheme. For every local Artin \(k\)-algebra \(A\) with
residue field \(k\), every closed equivalence relation on
\(\Spec A\) is effective if
\(\dim_k A\le 6\) or \(\mm^3=0\).
\end{theorem}

Thus the least possible nilpotency index is \(4\). The minimum length
lies between \(7\) and \(12\), both with and without a homogeneity
requirement. Its exact value in either setting remains open.

The plane example restricts Raicu's relation \cite[\S50, p.~253]{K}
to a smaller subscheme of Hua's plane scheme. We make the ideal of two
quadratic invariants square-zero. Its module structure then identifies
the obstruction with the one in the four-generator example. The
lower bounds use a filtered form of Raicu's least-degree cocycle
argument \cite[Lemma~4.3]{R}. The point is to correct the subalgebra
of approximate invariants as the order increases. We need exactness
in the associated graded complex formed \emph{after} taking tensor
powers over each such subalgebra.

\section{Two schemes with the same obstruction}

Write \(D_j(C)=A^{\otimes_C j}\), so
\(D_2(C)=(A\kk A)/J_C\). Use subscripts for tensor positions.
Thus \(p_{13}(a\otimes b)=a_1 b_3\) in \(D_3(C)\), with similar
notation for \(p_{12},p_{23}\). Write
\[
 d(w)=p_{23}(w)-p_{13}(w)+p_{12}(w).
\]
In \(D_3(k)\), transitivity is the inclusion of \(p_{13}(I)\) in
the ideal generated by \(p_{12}(I)\) and \(p_{23}(I)\). Indeed, this
is the condition for the first and third projections on the scheme
of composable pairs to factor through \(R\).
Imposing \(p_{12}(J_C)\) and \(p_{23}(J_C)\) gives \(D_3(C)\).

We use the following test from Raicu's construction
\cite[\S50, (50.1)--(50.2)]{K} and Hua's comparison
\cite[Lemma~3, pp.~2--3]{H}. If \(d(z)=0\) in \(D_3(C)\), then
\(I=J_C+(z)\), using any lift of \(z\) to \(A\kk A\), defines
an equivalence relation. On points with equal restrictions to \(C\),
the equation says \(z(a,c)=z(a,b)+z(b,c)\), which also implies
reflexivity and skew symmetry. Suppose \(A\) is nonnegatively graded
with \(A_0=k\) and \(C\) is a graded subalgebra. If \(z\ne0\) is
homogeneous of degree greater than the top degree of \(A\), the
relation is non-effective. Indeed every
invariant has difference zero in \(D_2(C)\) since its difference
belongs to \((z)\) and has smaller degree. Hence \(J_B=J_C\).

\subsection{The common module}

Take \(T=k[m,n]/(m,n)^2\) and \(\ttt=(m,n)\subset T\).
For \((a,t)=(1,1),(1,0)\) or \((0,0)\) set
\[
 A=T[x,y]/\bigl(x^2-t(n-m),\, y^2-a xy-tm\bigr),\qquad
 u=mx+ny,\qquad C=T[u].
\]
Give \(x,y\) degree one and \(m,n\) degree \(1+t\).
The successive monic equations make \(A\) free over \(T\) on
\(1,x,y,r=xy\). In particular \(C=k\oplus km\oplus kn\oplus ku\)
has square-zero radical. For \(t=0\) the Hilbert function is
\((1,4,5,2)\). For \(t=1\), eliminating \(m=y^2-xy\) and
\(n=x^2+m\) gives the plane algebra in Theorem~\ref{main},
with Hilbert function \((1,2,3,4,2)\).

Put \(S=A/\ttt A=k[x,y]/(x^2,y^2-a xy)\).
In \(D_j(T)\), the ideal \(\ttt D_j(T)\) identifies with
\[
 m S^{\otimes_k j}\oplus n S^{\otimes_k j}.
\]
Indeed the tensors of the four basis elements give a free \(T\)-basis,
and \(\ttt^2=0\) makes the action on this ideal factor through
\(S^{\otimes_k j}\). To pass to \(D_j(C)\) one imposes
\[
 \rho_{ij'}=m(x_i-x_{j'})+n(y_i-y_{j'})=0
 \qquad (1\le i<j'\le j).
\]
These relations already lie in the displayed ideal. In particular
its image in \(D_2(C)\) is precisely
\begin{equation}\label{module}
 (mF\oplus nF)/F\rho_{12},\qquad F=S\kk S .
\end{equation}
This description applies even when \(x^2\ne0\) in \(A\).

\subsection{The equation and its value in characteristic two}

Take
\[
 z=mxy\otimes x-x\otimes mxy=m x_1x_2(y_1-y_2)
 \quad\text{in } D_2(C).
\]
To see that \(d(z)=0\), eliminate \(n\) between \(\rho_{12}\)
and \(\rho_{23}\). This gives \(m\Delta=0\), where
\[
 \Delta=(x_1-x_2)(y_2-y_3)-(x_2-x_3)(y_1-y_2).
\]
Since \(x_i^2=0\) in the \(S\)-factors, expansion gives
\begin{align*}
 -(x_1+x_2+x_3)\Delta
 &=x_2x_3(y_2-y_3)-x_1x_3(y_1-y_3)\\
 &\hspace{12mm}+x_1x_2(y_1-y_2).
\end{align*}
After multiplication by \(m\) this is exactly the cocycle equation.

For nonvanishing write
\[
 U=r_1 x_2,\qquad V=x_1 r_2,\qquad W=r_1 y_2,\qquad L=y_1 r_2 .
\]
These form a basis of \(F_3\). In \eqref{module} the relations
on its two copies are the multiples of \(\rho_{12}\) by \(F_2\).
Here is the full multiplication table at that degree.
\begin{equation}\label{products}
\begin{array}{c|l@{\qquad}c|l}
 f & f\rho_{12} & f & f\rho_{12}\\ \hline
 r_1 & -mU-nW & r_2 & mV+nL\\
 x_1x_2 & n(U-V) & y_1y_2 & (m+a n)(W-L)\\
 x_1y_2 & -mV+n(W-aV) & y_1x_2 & mU+n(aU-L)
\end{array}
\end{equation}
For \(a=1\) define a linear functional by the table
\[
\begin{array}{c|rrrr}
 & U & V & W & L\\ \hline
 m & 0 & -1 & 1 & 0\\
 n & 1 & 1 & 0 & 1
\end{array}
\]
It kills all six products in \eqref{products} and takes value
\(1\) on \(z=m(U-V)\) over every field. The degree
of \(z\) is \(4+t\), one more than the top degree of \(A\).
The test above proves non-effectivity in both rows of
Theorem~\ref{main}.

For comparison, when \(a=t=0\) the rows \((1,-1,0,0)\)
and \((0,0,-1,1)\) give a functional taking value \(2\) on \(z\).
In characteristic \(2\) one has \(z=(r_1+x_1y_2)\rho_{12}\)
before taking the quotient in \eqref{module}. Thus changing
\(y^2=0\) to \(y^2=xy\) in the four-generator example is what
allows this equation to survive in characteristic \(2\).

\subsection{Identification on the plane}

In Hua's notation \cite[\S3.1, p.~3]{H} our \(x,y\) are
his \(x_1,x_2\) on a single copy of the plane. Put
\[
 f_1=x^2,\qquad f_2=xy-y^2,\qquad f_3=y^3 .
\]
For \(a=t=1\) we have \(m=-f_2,\ n=f_1-f_2,\ u=f_3\),
so \(C=k[f_1,f_2,f_3]\). Hua takes the quotient by
\((f_1^2,f_2^2,f_3^2)\). The ideal \((f_1,f_2)^2\) contains
these three squares since \(f_3=-xf_2+y(f_1-f_2)\).
It also kills \(f_1 f_2\), the degree-four product annihilated
by Hua's separating form \cite[\S3.6, Lemma~6, p.~5]{H}.

In our tensor notation the last equation of Raicu's relation
\cite[p.~253]{K} becomes
\[
 w=(x_1y_2-y_1x_2)y_2^3
   =(mx_1+ny_1)(x_1y_2-y_1x_2)
   =-mU+n(W-U)
\]
in \(D_2(C)\). By \eqref{products}, \(nU=nV\) and
\(n(W-V)=mV\). Hence \(w=-z\). This proves the claimed
identification and verifies the restricted relation directly.

\subsection{Invariants and proper restrictions}

In all three cases \(B=C\). Indeed, invariance amounts to having
zero difference in \(D_2(C)\) by the degree test. Reduction to
\(S\kk S\) first shows that an invariant is a scalar plus
\(mp+nq\) with \(p,q\in S\). By \eqref{module} we need
\[
 (\dd p,\dd q)=f(\dd x,\dd y)\quad\text{in }F^2 .
\]
In degree one this gives a scalar multiple of \((\dd x,\dd y)\).
In degree two take \(f\) linear. The absence of mixed terms in
\(f\dd x\) forces the coefficients of \(y_1,y_2\) to vanish and
those of \(x_1,x_2\) to agree. The absence of mixed terms in
\(f\dd y\) then forces \(f=0\). Since \(S\) has top degree two,
this leaves exactly \(C\).

Every nonzero proper ideal of \(A\) contains a nonzero socle
element, by multiplying by the last power of \(\mm\) that gives
a nonzero product. The socle is spanned by \(mr,nr\).
Indeed a socle element is killed by \(\ttt\), hence belongs to
\(\ttt A=mS\oplus nS\) by freeness over \(T\), and
\(\soc S=kr\) by multiplication by \(x,y\).
Suppose \((b m+c n)r\) vanishes in a proper quotient with
\((b,c)\ne(0,0)\). In the corresponding quotient of \(D_2(C)\),
both \((b m+c n)U\) and \((b m+c n)V\) vanish.
If \(b\ne0\), subtract and use \(n(U-V)=0\) to obtain \(z=0\).
If \(b=0\), then \(nW=nL=0\), hence \(mU=mV=0\) by
\eqref{products}. The restricted ideal is therefore generated by
the differences of the image of \(C\). This proves effectivity on
every proper closed subscheme, including trivially the empty one.

\section{A two-dimensional ideal of additional equations}

The extra ideal \(I/J_B\) in the preceding non-effective examples
is a line. Indeed \(x_1,x_2\) kill \(z\), and multiplication by
\(y_1,y_2\) gives multiples of \(mr_1r_2\), which vanishes by
the products of \(\rho_{12}\) with \(r_1x_2,r_1y_2\).
In fact, whenever the extra ideal is a line, its generator has
to be a cocycle, even in the absence of a grading.

\begin{lemma}
If \(I/J_B=kz\) is one-dimensional in \(D_2(B)\), then
\(z\) represents a nonzero class in \(H^1(A/B,\Gadd)\), the
cohomology at the middle term of
\(A\xrightarrow{\dd}D_2(B)\xrightarrow{d}D_3(B)\).
\end{lemma}
\begin{proof}
Each copy of \(\mm\) kills \(z\), since a nilpotent operator on
a line is zero. Thus transitivity gives
\[
 p_{13}(z)=u_3p_{12}(z)+v_1p_{23}(z)
\]
for some \(u,v\in A\). Multiplying slots \(2,3\) and then,
in the original equality, slots \(1,2\), shows that \(u,v\)
both have residue \(1\), by reflexivity. Multiply by
\(v_1^{-1}u_3^{-1}\). The left side is unchanged and each
term on the right loses its coefficient. This gives \(d(z)=0\).
If \(z=\dd b\) in \(D_2(B)\), then \(\dd b\in I\) in
\(A\kk A\), giving \(b\in B\) and \(z=0\), a contradiction.
\end{proof}

At the same length, one additional generator can produce a
two-dimensional ideal.

\begin{proposition}\label{three}
Over every field there is a homogeneous non-effective relation at
length \(12\) for which \(I/J_B\) is principal of dimension two.
It becomes effective on every proper closed subscheme.
\end{proposition}
\begin{proof}
With the same square-zero extension \(T\) of \(k\), take
\[
 A=T[x]/(x^4),\qquad C=T[mx+nx^2],\qquad
 z=n X^2 Y^2(X-Y),\quad X=x_1,\ Y=x_2.
\]
Assign weights \(2,1,1\) to \(m,n,x\). Then \(A\) has top
degree \(5\) and \(z\) has degree \(6\). In the triple tensor over
\(C\), eliminating \(m\) between the two adjacent differences of
\(mx+nx^2\) gives
\[
 n(x_1-x_2)(x_2-x_3)(x_1-x_3)=0 .
\]
Multiplication by \(x_1x_2+x_2x_3+x_3x_1\) gives \(d(z)=0\)
by expansion. As in \eqref{module}, the image of \(\ttt D_2(T)\)
in \(D_2(C)\) is
\[
 (mF\oplus nF)/F\rho,\qquad F=k[X,Y]/(X^4,Y^4),\qquad
 \rho=m(X-Y)+n(X^2-Y^2).
\]
The \(F\)-linear map to \(F\) sending \(m\) to \(-(X+Y)\) and
\(n\) to \(1\) annihilates \(\rho\). It detects both \(z\) and
\(Xz=-Yz=-nX^3Y^3\). The latter is killed by the maximal ideal.
This proves the dimension assertion and non-effectivity for
\(I=J_C+(z)\).

Here too \(B=C\). Modulo scalars an invariant has the form
\(mp(x)+nq(x)\), and applying the map just used to its difference
gives
\[
 q(X)-q(Y)=(X+Y)(p(X)-p(Y)).
\]
Comparing the coefficients of \(X^2Y,X^3Y\) forces \(p\) to
be linear up to a constant. Then \(q=q(0)+p'(0)x^2\), as required.

A proper nonzero quotient kills some \((bm+cn)x^3\), with
\((b,c)\ne(0,0)\), by the socle argument above.
If \(c\ne0\), use \(mX^2Y^2(X-Y)=0\), obtained by multiplying
\(\rho\) by \(X^2Y^2\), to see that \(z\) dies. If \(c=0\),
then \(mX^3=mY^3=0\) and the products \(X^3\rho,Y^3\rho\)
kill both terms of \(z\). Again only differences remain.
\end{proof}

The numbers in the examples can also be expressed as lengths of
schemes. In each case \(\dim_k D_2(B)=36\). Indeed, with
\(S=k[x]/(x^4)\) in Proposition~\ref{three} and \(S\) as in
\eqref{module} otherwise, write \(F=S\kk S\).
In both presentations the annihilator in \(F\) of the relation
vector is the annihilator of the diagonal ideal
\(\ker(F\to S)\). This ideal is generated by the differences
of the variables, and \(X^2-Y^2\) is a multiple of \(X-Y\).
The coefficient of \(r\), or of \(x^3\) in the one-variable case,
gives a nondegenerate multiplication pairing on \(S\), since every
nonzero ideal contains the socle line. Its tensor square gives
such a pairing on \(F\). Under it the annihilator of an ideal is
its orthogonal complement, so the annihilator of the diagonal ideal
has dimension \(\dim_k S=4\). Imposing the relation vector therefore
subtracts \(16-4=12\) from \(\dim_k D_2(T)=48\).
Thus \(R\) has length \(35\) for the two relations of
Theorem~\ref{main} and \(34\) in Proposition~\ref{three}.

\section{Lifting differences without a grading}

Use the maximal ideal filtrations of the local rings \(D_j(C)\).
Their maximal ideals are generated by the copies of \(\mm\), since
the resulting ideal is nilpotent with quotient \(k\). Thus the
filtration is by total order in the tensor factors. Insertions of
\(1\) and multiplication of adjacent factors preserve it.

\begin{proposition}\label{lifting}
Suppose for every \(k\)-subalgebra \(C\subseteq A\) the sequence
\begin{equation}\label{graded}
 \gr A\xrightarrow{\gr\dd}\gr D_2(C)
       \xrightarrow{\gr d}\gr D_3(C)
\end{equation}
is exact in the middle. Then every closed equivalence relation
on \(\Spec A\) is effective.
\end{proposition}

\begin{proof}
We use the following step at each order \(s\). The subalgebra
may change, so we first discard differences redundant at the
current order. This ensures that errors involving those still
needed can be absorbed by Nakayama's lemma.

Put \(D=A\kk A\) and let \(\MM\) be its maximal ideal.
For the given relation ideal \(I\) we prove inductively that
\begin{equation}\label{step}
 I+\MM^s=J_C+\MM^s
\end{equation}
for some \(C\). For \(s=1\) take \(C=k\), since multiplication
\(\mu:D\to A\) kills \(I\) by reflexivity. Given \eqref{step},
choose \(c_i\in C\) such that the images of their differences
minimally generate the common ideal modulo \(\MM^s\). Replace
\(C\) by the subalgebra they generate. This preserves \eqref{step}
and now \(J_C=(\dd c_i)_i\) by the product rule for differences.
We have
\begin{equation}\label{minimal}
 J_C\cap\MM^s\subseteq\MM J_C,\qquad
 \MM J_C+\MM^{s+1}=\MM I+\MM^{s+1}.
\end{equation}
Indeed a linear combination of the \(\dd c_i\) in \(\MM^s\)
has no unit coefficient, by minimality. The second equality follows
by multiplying \eqref{step} by \(\MM\).

The image of \(I\) in \(D_2(C)\) has order at least \(s\).
Let \(W\) be its image in \(\gr^s D_2(C)\). For \(w\in W\),
transitivity gives
\[
 p_{13}(w)=p_{12}(u)+p_{23}(v),\qquad u,v\in W ,
\]
where we use the induced maps on the associated graded rings.
In fact one can first project the transitivity inclusion to
\(D_3(C)\) and then replace every multiplier by its residue
in degree \(s\). This uses no containment \(J_C\subseteq I\).
Multiplying slots \(2,3\) gives \(w=u\) since \(\mu(v)=0\),
and multiplying slots \(1,2\) gives \(w=v\).
This is the filtered counterpart of \cite[Lemma~4.3]{R}.
Consequently \((\gr d)(w)=0\), so \eqref{graded} yields for
each \(f\in I\)
\[
 f\equiv \dd a_f+q_f\pmod{\MM^{s+1}},
 \qquad a_f\in\mm^s,\quad q_f\in J_C .
\]
Here we used that the filtration on \(D_2(C)\) is the quotient
filtration of \(D\).

Lift the chosen generators to \(f_i\in I\) with
\(f_i\equiv\dd c_i\pmod{\MM^s}\). Then \(q_{f_i}-\dd c_i\)
lies in \(J_C\cap\MM^s\). For \(f\in I\cap\MM^s\) the same
holds for \(q_f\). By \eqref{minimal} we obtain the corrections
\[
\begin{array}{rcll}
 f_i &\equiv& \dd(c_i+a_{f_i}) &\pmod{\MM I+\MM^{s+1}},\\
 f   &\equiv& \dd a_f &\pmod{\MM I+\MM^{s+1}}
      \quad(f\in I\cap\MM^s).
\end{array}
\]
The left sides together generate \(I\) by the choice modulo
\(\MM^s\). The right sides belong to \(I+\MM^{s+1}\) and
generate its image modulo \(\MM^{s+1}\) by Nakayama's lemma.
Their arguments generate the required subalgebra for \(s+1\).
Nilpotence of \(\MM\) now gives \(I=J_C\) for some \(C\).
\end{proof}

\section{Exactness for short algebras and cube-zero radicals}

We verify \eqref{graded} by reducing modulo ideals contained in
\(C\) and finding filtered linear retractions. For the length bound,
the key constraint is that \(C\) acts faithfully on the vector space
\(A/C\) once we have divided out the conductor.

\begin{lemma}\label{reductions}
Give \(C\) the filtration \(C\cap\mm^s\).
\begin{enumerate}
\item A filtration-preserving \(C\)-linear retraction \(A\to C\)
implies \eqref{graded}.
\item If \(K\subseteq C\) is a proper ideal of \(A\), exactness
for \(C/K\subseteq A/K\) implies exactness for \(C\subseteq A\).
\end{enumerate}
Both assertions hold also for vanishing in all positive degrees
of the additive Amitsur complex and its associated graded complex.
\end{lemma}
\begin{proof}
In cohomological degree \(j-1\) the complex has term \(D_j(C)\)
and differential the alternating sum of insertions of \(1\),
starting with a plus sign on the left. Its first differential is
\(-\dd\), with the same image as \(\dd\).
Given a retraction \(\pi\), the maps
\[
 a_1\otimes\cdots\otimes a_j\longmapsto
 \pi(a_1)a_2\otimes\cdots\otimes a_j,\qquad j\ge2,
\]
are balanced over \(C\) and preserve total order. They contract
the complex in positive degrees since the first insertion gives
the identity and the remaining insertions cancel in pairs with
those after contraction. This passes to associated graded spaces.

For the second assertion one has strict exact sequences
\[
 0\longrightarrow K\longrightarrow D_j(C)\longrightarrow
 (A/K)^{\otimes_{C/K}j}\longrightarrow0 .
\]
The kernel on the right is spanned by tensors having a factor in
\(K\). As \(K\) is an ideal contained in \(C\), such a factor
can absorb every other factor by balancing. Thus the kernel is
the copy of \(K\) in the first slot. Multiplication back to \(A\)
shows that its induced filtration is \(K\cap\mm^s\), and the
surjection gives the quotient filtration. On these copies of
\(K\) the differentials alternate between zero and the identity,
starting with zero. The long exact sequences in cohomology, before
and after passing to associated graded spaces, prove the claim.
\end{proof}

For \(C=A\) exactness is immediate. Otherwise divide out the conductor
\[
 K=\{c\in C:cA\subseteq C\}.
\]
This is the largest ideal of \(A\) contained in \(C\), so the new
conductor is zero. Neither length nor nilpotency index increases.
Write \(E=C\cap\mm\) and \(\epsilon:A\to k\) for the residue map.

\subsection{Cube-zero radicals}

Suppose \(\mm^3=0\). Then \(E\cap\mm^2=0\), since every line
in \(\mm^2\) is an ideal. In particular \(E^2=0\).
Choose a \(k\)-linear projection \(\mm\to E\) killing \(\mm^2\),
and extend by the identity on \(k\). This is filtered and
\(C\)-linear since it kills \(E\mm\) and \(E^2=0\).
Lemma~\ref{reductions} and Proposition~\ref{lifting} give effectivity.

\subsection{Length at most six}

Suppose \(\dim_k A\le6\). If \(C=k\), use \(\epsilon\).
If \(\dim_k C=2\), write \(C=k\oplus kt\) with \(t^2=0\).
Choose \(h\) with \(t\in\mm^h\setminus\mm^{h+1}\) and a linear
form \(\lambda\) equal to \(1\) on \(t\) and zero on
\(k+\mm^{h+1}\). Then
\[
 b\longmapsto\epsilon(b)+\lambda(b)t
\]
is a filtered retraction. It is \(C\)-linear since
\(\lambda(tb)=\epsilon(b)\).

Let \(\dim_k C\ge3\). The \(C\)-module \(Q=A/C\) is faithful
by the conductor reduction. Write \(q=\dim_k Q\), \(e=\dim_k EQ\).
Lifts of a basis of \(Q/EQ\) generate \(Q\) over \(C\).
Evaluating the action of \(E\) on these generators thus embeds
\(E\) in \((EQ)^{q-e}\). Hence
\[
 2\le\dim_k E\le e(q-e),\qquad q\le3.
\]
It follows that \(\dim_k C=q=3\) and \(e=1\) or \(2\).

\paragraph{The cyclic case \(e=2\).}
Here \(Q\) is cyclic, thus free of rank one by dimension.
Take \(x\in\mm\) lifting a generator, so \(A=C\oplus Cx\).
Write \(x^2=b+cx\) with \(b,c\in C\). In \(A/EA\), the
two-dimensional local algebra with basis \(1,\bar x\), one has
\(\bar x^2=0\). Thus \(b,c\in E\) and \(b=x^2-cx\in\mm^2\).
Projection along \(Cx\) is filtered. Indeed, expand a product
of \(s\) elements of \(\mm=E+Cx\) and repeatedly replace
\(x^2\) by \(b+cx\). Each replacement preserves a lower bound
on the order, counting \(x\) and factors in \(E\) with weight one
and \(b\) with weight two. Every resulting constant term therefore
lies in \(C\cap\mm^s\).

\paragraph{The case \(e=1\).}
Nilpotence gives \(E^2Q=0\), so \(E^2=0\) by faithfulness.
The ideal \(P=EA\) has dimension three since \(P/E=EQ\),
and \(P^2=0\). Its socle \(\{p\in P:\mm p=0\}\) is nonzero
and meets \(E\) trivially by the conductor condition. As \(E\)
has codimension one in \(P\), the socle is a line \(kz\) and
\(P=E\oplus kz\).

If \(\dim_k\mm P=1\), then \(\mm P=kz\).
Projection \(P\to E\) along \(kz\) is filtered, since every
nonzero \(P\cap\mm^s\) is an ideal and must contain the socle
line of \(P\). Extend the projection to \(\mm\to E\) by zero
on a filtered vector space complement of \(P\) in \(\mm\).
Such a complement is obtained by extending bases on each successive
filtration quotient and lifting the added basis vectors.
Together with the identity on \(k\) this gives a filtered
\(C\)-linear retraction, since \(E\mm\subseteq kz\) and \(E^2=0\).

The remaining possibility is \(\dim_k\mm P=2\), since
\(\mm P=0\) would make all of \(P\) its socle. Choose
\(u\in E\setminus\mm P\), possible since \(\mm P\) contains
\(kz\). Then \(P=Au\) by Nakayama's lemma, and multiplication
by \(u\) induces an isomorphism \(A/P\to P\) of \(A\)-modules
by \(P^2=0\) and dimension. Consequently \(A/P\) is a local
algebra of length three with one-dimensional socle. Its radical
has nonzero square, hence has one generator and cube zero.
Choose \(0\ne v\in E\cap\mm P\) and write \(v=ux\) for
\(x\in\mm\). Since \(v\) is outside the socle, the image of
\(x\) generates the radical of \(A/P\). Thus \(ux^2\) spans \(kz\).

In \(D_2(C)\) we have \(u\dd x=\dd v=0\), so
\(\dd(ux^2)=u(x_1+x_2)\dd x=0\).
Adjoining \(z\) to \(C\) therefore leaves every \(D_j(C)\)
unchanged. Indeed the new balancing equations hold in each
adjacent pair of slots, and the filtrations are still given by
the same maximal ideals. Now \(C[z]=k+P\). Reducing modulo \(P\)
by Lemma~\ref{reductions} leaves the residue retraction
\(A/P\to k\). This finishes the verification of \eqref{graded}
and, by Proposition~\ref{lifting}, the proof of Theorem~\ref{main}.

\begin{corollary}
For either size hypothesis of Theorem~\ref{main}
(\(\dim_k A\le6\) or \(\mm^3=0\)), the additive Amitsur
cohomology \(H^i(A/C,\Gadd)\) vanishes for every \(k\)-subalgebra
\(C\subseteq A\) and every \(i>0\).
\end{corollary}
\begin{proof}
The reductions just used preserve vanishing in positive degrees
by Lemma~\ref{reductions}, and adjoining \(z\) preserves the
entire complex.
\end{proof}

\begin{corollary}
In arbitrary length, \(R\) is effective if \(\dim_k(A/B)\le1\).
\end{corollary}
\begin{proof}
Only codimension one needs consideration. The radical \(K\) of
\(B\) acts nilpotently on the line \(A/B\), hence trivially.
Thus \(KA\subseteq B\cap\mm=K\).
Reduce the relative ideal \(I/J_B\) in \(D_2(B)\) modulo \(K\)
as in Lemma~\ref{reductions}. Its image defines the restricted
relation on \(\Spec(A/K)\), whose invariant ring is \(B/K\).
Indeed a difference in the image lifts to an element of \(I/J_B\)
up to an element of \(K\), and multiplication shows the latter
element is zero. The same argument shows the projection is injective
on \(I/J_B\). Since \(A/K\) has length two, the restricted relation
is effective, so the image and hence \(I/J_B\) vanish.
\end{proof}

\paragraph{Acknowledgements.}
Michel Hua's question about shorter examples \cite[p.~2 and Remark~10, pp.~7--8]{H} motivated this work.
In its \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{working paper}, Gemini 4 Neon gave the length-\(12\) plane and three-generator examples, the four-generator example with \(y^2=0\) and the cube-zero bound.
GPT-6.3 Astra developed the common module calculation, the fourth-power-zero example in all characteristics, the restriction argument and the filtered proof of the lower bounds.
No human has checked the proofs.

\end{document}